\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Translation-Invariant Gibbs States of the Classical O(N) Model},
 pdfauthor={Sayed Barez},
 pdfsubject={Gibbs states, spontaneous magnetization and the Lee-Yang theorem}}
\newtheorem{thm}{Theorem}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\GG}{\mathcal G}
\newcommand{\T}{\mathcal T}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\om}{\mathbb S^{N-1}}
\newcommand{\ep}{\varepsilon}
\newcommand{\1}{\mathbf 1}
\DeclareMathOperator{\tr}{Tr}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\re}{Re}
\title{Translation-Invariant Gibbs States\\[2pt]of the Classical $O(N)$ Model}
\author{Sayed Barez}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We classify the translation-invariant zero-field Gibbs states of the nearest-neighbor ferromagnetic $O(N)$ model on $\mathbb Z^d$ for $N\ge2$, $d\ge1$ and $0<\beta<\infty$, using the finite-graph Lee--Yang theorem of D'Ambrosio. At zero spontaneous magnetization there is a unique translation-invariant state. At positive magnetization $m$, each unit vector $u$ determines a unique state with mean $mu$, and every translation-invariant state is a unique mixture of these states. The same classification holds under invariance by a finite-index sublattice. The proof recovers a Gibbs law from two adjacent layers, uses transverse fields to determine the length of the mean in every ergodic component, and separates higher moments with sparse local fields. The zero-field pressure is differentiable in $\beta$, and the spontaneous magnetization is continuous at every positive finite inverse temperature.
\end{abstract}

\section{Introduction}

Consider unit spins $S_x\in\om\subset\R^N$ at the sites of $\Z^d$,
with normalized uniform single-site measure. We take $N\ge2$,
$d\ge1$ and $0<\beta<\infty$. For a finite set $\Lambda$, given
the exterior spins, the conditional density is proportional to
\begin{equation}\label{eq:model}
  \exp\biggl(\beta\!\!
     \sum_{\substack{\{x,y\}\cap\Lambda\ne\varnothing\\ |x-y|_1=1}}
                                  S_x\cdot S_y\biggr).
\end{equation}
Each undirected bond is counted once. A Gibbs state is a probability
law with these conditional distributions in every finite set.
A state is stationary if it is invariant under all lattice translations.
Let $\GG_{\rm stat}$ be the compact convex set of stationary Gibbs
states and put
\begin{equation}\label{eq:m}
      m=m(\beta)=\max_{\mu\in\GG_{\rm stat}}\mu(S_0^1)
                =\max_{\mu\in\GG_{\rm stat}}|\mu(S_0)|.
\end{equation}
The second equality follows from spin symmetry. The maximum exists
by compactness and the continuity of the finite-region kernels.
Limits of periodic boxes give stationary Gibbs states.

\begin{thm}[Classification]\label{th:main}
For the model \eqref{eq:model} the following alternatives hold.
\begin{enumerate}
\item If $m=0$, there is exactly one stationary Gibbs state.
\item If $m>0$, for each $u\in\om$ there is exactly one stationary
Gibbs state $\mu_u$ with $\mu_u(S_0)=mu$. Every stationary Gibbs
state has a unique representation
\begin{equation}\label{eq:mixture}
                        \mu=\int_{\om}\mu_u\,d\lambda(u)
\end{equation}
with $\lambda$ a Borel probability measure on the sphere. For
$R\in O(N)$ one has $R_*\mu_u=\mu_{Ru}$.
\end{enumerate}
The unique state in the first case and the states $\mu_u$ in the
second case have trivial spin tail. Every Gibbs state invariant
under a finite-index sublattice of $\Z^d$ is stationary.
\end{thm}

The distinction between an ergodic state and a general stationary
one is essential. In the ordered regime, a rotation-invariant
mixture has mean zero. Its spatial average nevertheless has length
$m$ almost surely. The mixing law in \eqref{eq:mixture} is recovered
from the direction of that average.

Let $p(\beta,h)$ denote the thermodynamic pressure per site with
the term $h\sum_x S_x^1$ added to the exponent. We use $h$ in the
same units as the exponent.
\begin{thm}[Thermodynamic consequences]\label{th:thermo}
One has $m(\beta)=\partial_h^+p(\beta,0)$. The zero-field pressure
$p(\beta,0)$ is continuously differentiable in $\beta$ and $m(\beta)$
is continuous on $(0,\infty)$. For $d\le2$, $m$ vanishes identically.
For $d\ge3$, writing $\beta_c=\inf\{\beta:m(\beta)>0\}$, one has
\[
                  0<\beta_c<\infty,\qquad m(\beta_c)=0 .
\]
\end{thm}

For ferromagnetic Abelian lattice systems, Pfister \cite{pfister}
studied the structure of translation-invariant equilibrium states
at temperatures of differentiability of the free energy. Here the
classification yields differentiability. Our subject is the isotropic
nearest-neighbor model. Theorem~\ref{th:main} leaves open the
possibility of nonperiodic Gibbs states. Continuity of the order
parameter alone gives no exponential decay estimate throughout
the region below the onset of magnetization.

\subsection*{Analytic input and strategy}

We use the following finite-graph result of D'Ambrosio
\cite[Theorems~1.1--1.2, version~2]{dam}. Write $S=(X,Y)$ with
$X=S^1$ and $Y=(S^2,\ldots,S^N)$. With the same single-spin
measure, allow on each edge of a finite graph the interaction
\[
        J_{xy} X_xX_y+Y_x^{\mathsf T} K_{xy}Y_y,\qquad
        J_{xy}\ge\|K_{xy}\|_{\mathrm{op}},\quad
        K_{yx}=K_{xy}^{\mathsf T},
\]
where the matrices are real. With complex fields coupled bilinearly
to the spins, the partition function is nonzero whenever
\begin{equation}\label{eq:cone}
              \re h_{x,1}>|\im h_{x,\perp}|
                         \qquad\text{at every site }x .
\end{equation}
We invoke this zero-free region for two perturbations. The first
has arbitrary real transverse fields and a positive longitudinal
quadratic term obtained using auxiliary spins. The second consists
of a small uniform field and random translates of local patterns.
We specify the relevant domains of holomorphy in each case.

The proof has three steps. First, a transfer operator bound forces
reflection symmetry of adjacent layers after conditioning on the
tail. Two consecutive layers determine the entire Gibbs state.
This supplies the tail triviality needed by both perturbations.
Second, a Gaussian transverse field with its long-wavelength part
removed permits us to prescribe a transverse mean in a variational
problem. Two choices of this mean force all ergodic components to
have radius $m$. Third, we ask whether two phases with the same mean
can differ in a local moment. At the first such degree the moment
difference is separately harmonic in the field variables. This
allows a finite choice of fields for which the rescaled pressure
would have unequal one-sided derivatives. Polynomial approximation
using \eqref{eq:cone} excludes this possibility.

\section{Periodic phases and entropy bounds}\label{sec:pre}

Put $\Gamma=2\Z^d$ and let $\GG$ be the set of $\Gamma$-invariant
zero-field Gibbs laws. In the proof, a \emph{phase} means a member
of $\GG$ ergodic for this action. Write $\gamma_D$ for conditional
expectation in a finite region $D$ according to \eqref{eq:model},
and $\T$ for the intersection of the exterior sigma fields of an
increasing sequence of cubes exhausting the lattice.

The ergodic components of a member of $\GG$ are Gibbs. Indeed an
invariant event can be approximated in probability by local events
and hence, by translating the approximants far enough in $\Gamma$,
by events outside any given finite set. Thus the invariant sigma
field is contained modulo null sets in each exterior sigma field.
Conditioning the Gibbs identities on it gives the assertion.
Similarly, conditioning on $\T$ gives almost surely a Gibbs law.
These identities can be checked on countable determining classes
of cylinder tests, including tests on the exterior. All configuration
spaces here are standard Borel spaces.

Let $P_L$ be the zero-field law on the even torus
$\Lambda_L=(\Z/L\Z)^d$, $L\ge4$, and put $V=L^d$. Use an ordinary
cube of side $L$ as a fundamental domain. Let $Q$ be the conditional
law in that cube given any exterior configuration. Relative entropy
satisfies
\begin{equation}\label{eq:surface}
                  H(Q\mid P_L)\le C_{\beta,d} L^{d-1}.
\end{equation}
Indeed only crossing and wrapping bonds differ. The exponent
difference is bounded in absolute value by a constant times the
surface size, and so is the log ratio of normalizers. The marginal
of any Gibbs law satisfies the same bound by convexity. We will
repeatedly use the entropy inequality
\begin{equation}\label{eq:entropy}
                 \nu(F)-H(\nu\mid P)\le\log P(e^F).
\end{equation}

For later use we record a conditional version. Let $\mu_L$ be
the cube restriction of a Gibbs law $\mu$. Choose disjoint sets
$D_j$ in the interior with no bond between different sets. If
$F_j$ depends only on spins in $D_j$ and $F_0$ only on the
complement, then
\begin{equation}\label{eq:local}
 \log P_L\bigl(e^{F_0+\sum_jF_j}\bigr)
 \ge \mu(F_0)+\sum_j\mu\bigl(\log\gamma_{D_j}e^{F_j}\bigr)
                                  - C_{\beta,d} L^{d-1}.
\end{equation}
The conditional kernels given the complement agree for $P_L$
and $\mu_L$ and are products over the $D_j$. Integrate them out
and apply \eqref{eq:entropy} on the complement. Relative entropy
of its marginal is bounded by \eqref{eq:surface} by data processing.
All perturbations in this inequality may be fixed after sampling
an independent random field.

\section{Tail conditioning and reflection symmetry}\label{sec:reflection}

\subsection{An antisymmetric perturbation of the transfer operator}

Fix one lattice direction and call the hyperplanes normal to it
layers. For an interlayer bond define
\[
 k(s,t)=e^{\beta s\cdot t}
     =\langle\phi(s),\phi(t)\rangle,\qquad
 \phi(s)=\bigoplus_{j\ge0}\sqrt{\beta^j/j!}\,s^{\otimes j}
\]
in a real Hilbert direct sum. For a finite transverse patch $D$
write $k_D$ for the product kernel and $\phi_D$ for the tensor
product map. Given a bounded skew-adjoint operator $A$ on its
Hilbert space, put
\begin{equation}\label{eq:skew}
             F_A(s,t)=\frac{\langle\phi_D(s),A\phi_D(t)\rangle}
                                  {k_D(s,t)} .
\end{equation}
The functions obtained with finite-rank $A$ span a dense subspace
of the continuous antisymmetric functions on two copies of the patch.
Indeed multiply a given function by the positive symmetric kernel,
approximate uniformly by polynomials in both configurations, and
antisymmetrize. Every monomial in the spins on one patch is a
coordinate of $\phi_D$ up to a nonzero factor since $\beta>0$.
Division by $k_D$ preserves uniform convergence.

\begin{lem}\label{lem:trace}
For each step between neighboring layers of the even torus, choose
any disjoint translates of $D$ within the layer. Let $F_{A,z}$ be
the corresponding two-layer translates of \eqref{eq:skew}. For
arbitrary real $|a_z|\le1$ and all sufficiently small real $\ep$,
\begin{equation}\label{eq:trace}
          \log P_L\exp\left(\ep\sum_z a_z F_{A,z}\right)
                                 \le C_A\ep^2 V .
\end{equation}
The choices may vary from one step to the next. The constants are
independent of the size of the torus.
\end{lem}
\begin{proof}
On each selected patch replace the kernel by
$\langle\phi_D(s),e^{\ep a_z A}\phi_D(t)\rangle$.
The exponential is orthogonal. The modified kernel is pointwise
positive for small $|\ep|$, uniformly on the patch configuration
space, since $k_D$ has a positive minimum. The logarithm of the
ratio to the original kernel is $\ep a_z F_A+O_A(\ep^2)$.

Write $\Phi$ for the tensor product map on a whole layer and
$W(s)$ for the product of intralayer Boltzmann weights. On the
space of square-integrable functions of a layer define
\[
                 Bf=\int\Phi(s)\sqrt{W(s)}f(s)\,ds .
\]
At finite width $B$ is Hilbert--Schmidt. The usual transfer operator
is $B^*B$. Because the selected patches in any step are disjoint,
the modified operator is $B^*U_jB$ for an orthogonal tensor product
$U_j$, using identities on unused sites. The periodic partition
functions are the traces of the respective products, by integration
of their kernels. H\"older's inequality for Schatten norms gives
\[
 \left|\tr\prod_{j=1}^L B^*U_jB\right|
 \le\prod_{j=1}^L\|B^*U_jB\|_L
 \le\|B\|_{2L}^{2L}
 =\tr (B^*B)^L .
\]
The summed error in the log ratios is $O_A(\ep^2V)$ since the
number of patches is at most $V$. This proves \eqref{eq:trace}.
\end{proof}

\begin{lem}\label{lem:swap}
For $\mu\in\GG$, almost every conditional law given $\T$ has
a two-layer marginal invariant under interchange of the two layers,
for every pair of consecutive layers in every lattice direction.
\end{lem}
\begin{proof}
Use patches that lie in an ordinary cube with both layers present,
without wrapping. For each fixed exterior choose
$a_z=\operatorname{sgn}Q(F_{A,z})$. The uniformity of
Lemma~\ref{lem:trace} permits this choice after conditioning.
Equations \eqref{eq:surface}, \eqref{eq:entropy} and
\eqref{eq:trace} imply, for small $\ep>0$,
\[
       \sum_z |Q(F_{A,z})|
                \le C L^{d-1}/\ep+C_A\ep V .
\]
Average over the exterior and use conditional Jensen to replace
the left side by the smaller sum
$\sum_z\mu(|\mu(F_{A,z}\mid\T)|)$. Within any fixed translation
class modulo $\Gamma$ choose a subgrid of positive density with
disjoint patches in each layer. The expectations are identical
on this grid by periodicity. Divide by the number of translates,
let $L\to\infty$, then let $\ep\downarrow0$. Each conditional
expectation vanishes almost surely. Countable dense families of
antisymmetric tests, exhaustion of the layers and countability of
the planes give the assertion.
\end{proof}

\subsection{Reconstruction from two consecutive layers}

\begin{lem}\label{lem:reconstruct}
Two Gibbs states of \eqref{eq:model} with identical joint law on
layers $0$ and $1$ coincide. This holds without translation
invariance.
\end{lem}
\begin{proof}
Suppose the joint law is known on a slab $[0,n]$, $n\ge1$.
Choose a finite patch $D$ of layer zero. Let $s$ be its spins,
$t$ their immediate predecessors on layer $-1$, and $\eta$ all
other spins in the known slab. Each site in $D$ has precisely one
neighbor outside the slab. Hence the law of $s$ given $t,\eta$ is
\begin{equation}\label{eq:posterior}
      \frac{w_\eta(s)k_D(s,t)}{Z_\eta(t)}\,ds,\qquad
                  Z_\eta(t)=\int w_\eta(s)k_D(s,t)\,ds .
\end{equation}
The positive function $w_\eta$ accounts for the intralayer bonds
touching $D$ and the bonds to layer one. This follows from the
full exterior kernel by conditioning again.

The known density of $s$ given $\eta$, divided by $w_\eta(s)$,
therefore gives the $k_D$-transform of the finite measure
$d\rho_\eta(t)=d\PP(t\mid\eta)/Z_\eta(t)$. For two candidate laws
these continuous transforms agree almost everywhere in $s$ and
hence everywhere. For the signed difference $\rho$ we obtain
\[
         0=\iint k_D(s,t)\,d\rho(s)d\rho(t)
                 =\left\|\int\phi_D(t)\,d\rho(t)\right\|^2 .
\]
All polynomial moments vanish, proving $\rho=0$. Thus the known
law determines the conditional law of $t$ given $\eta$, and then
\eqref{eq:posterior} determines the full joint law with the added
patch. Exhaust layer $-1$ and repeat the argument at either end
of the enlarged slab. This recovers all finite-dimensional laws.
\end{proof}

\begin{prop}\label{pr:tail}
Every phase has trivial spin tail and is invariant under reflection
in each coordinate bond plane. Its one-site marginal is independent
of the site. The last assertion also holds for every law in $\GG$.
\end{prop}
\begin{proof}
For almost every conditional law given the tail, reflect it in a
plane bisecting adjacent layers. The reflected law is Gibbs and
agrees on these layers by Lemma~\ref{lem:swap}. It agrees everywhere
by Lemma~\ref{lem:reconstruct}. Two consecutive such reflections
generate a translation by two, so the conditional laws are
$\Gamma$-invariant. Reflections also exchange any two neighboring
sites, giving constant one-site marginals.

For a phase this is a decomposition into $\Gamma$-invariant laws.
Ergodicity makes the conditional law almost surely constant.
Consequently the spin tail is independent of every local observable
and hence of itself. Integration gives the one-site assertion for
general $\mu\in\GG$.
\end{proof}

Write $M(\mu)=\mu(S_x)$, independent of $x$. Averaging over the
cosets of $\Gamma$ gives a stationary Gibbs law with this same mean.
Thus $|M(\mu)|\le m$. A stationary maximizer in \eqref{eq:m}
decomposes into phases of mean $me_1$, so the radius $m$ is attained
by a phase.

\section{Signs and the one-site second moment}\label{sec:signs}

\begin{prop}\label{pr:signs}
Every phase is invariant under every orthogonal transformation
fixing $M=M(\mu)$. If $M=ru$ with $r>0$ and $|u|=1$, then
\begin{equation}\label{eq:anis}
   \mu(S_0 S_0^{\mathsf T})
       =\Id/N+D_\mu(uu^{\mathsf T}-\Id/N),
                           \qquad 0<D_\mu\le1 .
\end{equation}
For $M=0$ the second moment is $\Id/N$. When $m>0$, the coefficients
$D_\mu$ for phases of radius $m$ are bounded away from zero.
\end{prop}

\begin{proof}
Choose an orthonormal frame. Write each component as a sign times
its amplitude $|S_x^j|$. All components are nonzero almost surely
by the one-site conditional density. Given the spins, independently
for each bond and each coordinate $j$, open the bond in that
coordinate with probability
\[
          1-\exp(-2\beta|S_x^j S_y^j|)
\]
if its signs agree, and with probability zero otherwise. The
decorated law is $\Gamma$-ergodic, since it is a factor of the
product of the phase with independent uniforms, a mixing system.

For $a=\beta|S_x^j S_y^j|$ the closed weight is $e^{-a}$ for
either sign product and the open weight is $e^a-e^{-a}$ for
equal signs. Hence a finite open cluster may be flipped in its
coordinate while keeping all bits and amplitudes fixed. Conditional
on the amplitudes and bits, the signs of finite clusters are
independent fair signs, also given the remaining cluster signs.
This follows by applying the finite flips to each prescribed finite
list of clusters, whose vertex sets range over a countable family.

\smallskip
\noindent\emph{Insertion in the graph marginal.}
Change the signs of all infinite clusters to positive in every
coordinate. This leaves the bits and amplitudes unchanged. We
first show that under the resulting law, conditional on the new
spins, the bits still have the original independent kernels.

In a cube $\Lambda$ retain its spins and internal bits. Relative
to the free decorated measure, the original marginal has density
at most $\exp(C|\partial\Lambda|)$ by the boundary energy comparison.
Under the free measure, given amplitudes and bits, all compatible
sign assignments have equal weight. Only internal clusters
touching the vertex boundary can be changed by the alignment,
at most $N|\partial\Lambda|$ clusters. For fixed amplitudes and
bits each resulting sign assignment therefore has at most
$2^{N|\partial\Lambda|}$ possible original assignments, including
all possible choices of the exterior. The same surface-order
bound on the log density follows for the aligned marginal.

The entropy chain rule now bounds the expected relative entropy
of the internal bits given the spins in $\Lambda$, relative to
their product kernels, by $C'|\partial\Lambda|$. Fix a finite
pattern of bits and a finite neighborhood of spins containing
their endpoints. Pack disjoint $\Gamma$-translates of the pattern
inside the cube with their neighborhoods inside as well. Conditional
relative entropy to a product law dominates the sum over disjoint
patterns of their marginal relative entropies, by the chain rule
and convexity. Conditioning each term only on its spin neighborhood
can only decrease this sum, since the reference there is determined
by the endpoints. The resulting expectations coincide by periodicity.
Their number is of volume order, so each vanishes. Increasing the
neighborhood and applying martingale convergence proves the claim.

One may now open any fixed finite list of bits with an absolutely
continuous change of the graph law. First make the incident signs
positive by flipping incident finite clusters as necessary.
Such changes are absolutely continuous even after alignment.
Indeed, the original finite flips commute with alignment, and
one may partition according to the countably many possible finite
cluster sets and sign choices. Infinite clusters already have
positive signs. Given the spins all selected bits can now be set
to open with positive product probability. This proves insertion
tolerance for the graph marginal, simultaneously in several
coordinates.

\smallskip
\noindent\emph{Uniqueness of the infinite cluster in one coordinate.}
We give the counting argument of Burton and Keane \cite{bk} in the
form needed here. The number of infinite clusters in a given
coordinate is constant almost surely. A finite number greater
than one is excluded by opening all internal edges of a fixed
cube meeting two infinite clusters with positive probability.
If there were infinitely many, a fixed cube could meet three with
positive probability. Opening its internal edges would produce a
connected cube whose removal leaves at least three infinite
components of its cluster. The exterior components are unchanged
by this insertion.

Place disjoint translates of the cube on a fixed subgrid of
$\Gamma$ in a large box. Contract every such connected branching
cube strictly inside. In each connected component of the box graph
take a spanning tree and prune to the minimal subtree containing
its boundary vertices. Each contracted branching cube still has
degree at least three there. Indeed its three separated exterior
branches reach the boundary without using the cube, and contractions
of other disjoint connected cubes cannot join them. The number
of such vertices is bounded by the number of boundary vertices
by the tree degree sum. This contradicts the positive expected
density of branching cubes.

\smallskip
\noindent\emph{Symmetry and strict anisotropy.}
When an infinite cluster exists its sign is deterministic by
ergodicity and uniqueness. At every site the mean in that coordinate
is therefore the cluster sign times the expected amplitude on the
event of infinite membership. If the mean is zero, no site can
belong to such a cluster with positive probability. Flipping the
finitely many finite clusters meeting a local test then proves
invariance under reflection in that coordinate. Apply this to
every direction perpendicular to $M$, or every direction if $M=0$.
These reflections generate the stated stabilizer. Symmetry and the
unit trace give the claimed matrix form.

For $M=ru\ne0$ fix $v\perp u$ of unit length and take two coordinate
axes $a=(u+v)/\sqrt2$, $b=(u-v)/\sqrt2$. Both coordinate means are
positive. Thus both infinite clusters exist with positive signs.
A fixed large cube containing zero meets both with positive
probability. Opening the internal bonds in both coordinates puts
zero in both clusters with positive probability. Finite-cluster
flips eliminate every other contribution to the product, giving
\[
 \frac{D_\mu}{2}=\mu\bigl((a\cdot S_0)(b\cdot S_0)\bigr)
 =\E\left[|(a\cdot S_0)(b\cdot S_0)|
                  \,\1_{\{0\text{ belongs to both infinite clusters}\}}\right]>0 .
\]
The longitudinal second moment is at most one, giving $D_\mu\le1$.

Finally minimize the longitudinal second moment in the compact
set of laws in $\GG$ having mean $me_1$ for $m>0$. Every phase
in their ergodic decompositions has this same mean almost surely
by maximality, hence has strictly positive anisotropy. The minimum
of the averaged anisotropy is therefore positive, and some phase
attains it by decomposition. Rotations give the uniform bound.
\end{proof}

\section{Prescribing the transverse mean}\label{sec:pin}

Suppose $m>0$. Fix $Q\in\R^{N-1}$ with $q=|Q|<m$ and $K\ge1$.
For real $s>0$ define
\begin{equation}\label{eq:uk}
 U_K(s)=\sup_{\mu\ {\rm phase}}
 \left\{s M_1(\mu)-\bigl(\mu(X_0^2)-1/N\bigr)
                          -K|M_\perp(\mu)-Q|^2\right\}.
\end{equation}
The transverse mean is $M_\perp(\mu)=\mu(Y_0)$. The square in
\eqref{eq:uk} is evaluated in each phase. For a mixture, squaring
its mean before decomposing would give a different optimization.

\begin{prop}\label{pr:hol}
The decreasing limit $U(s)=\lim_{K\to\infty}U_K(s)$ is finite
on the positive axis and extends holomorphically to $\re s>0$.
\end{prop}

\subsection{A Gaussian perturbation}

Let $B_R$ act on fields by averaging over translates of
$\{0,\ldots,R-1\}^d$ on the torus. The matrix
$C_R=\Id-B_R^*B_R$ is positive semidefinite by contraction in
$\ell^2$, has zero row sums and has finite range for fixed $R$.
Let $g_x\in\R^{N-1}$ be a centered Gaussian field with independent
components each of covariance $C_R$. For $t>0$ set
\begin{align}
 V_t(S,g;s)
   &=t\sum_x\bigl(sX_x+(K-1)X_x^2+2KQ\cdot Y_x\bigr)
                      +\sqrt{2Kt}\sum_x g_x\cdot Y_x,\label{eq:tilt}\\
 F_{L,t,R,K}(s)
   &=\frac{1}{tV}\E_g\log P_L(e^{V_t})
                      -\bigl(K-1/N+Kq^2\bigr).\label{eq:F}
\end{align}

\begin{lem}\label{lem:pinlimit}
For real $s>0$ the successive upper and lower limits of
\eqref{eq:F}, first as $L\to\infty$, then $t\downarrow0$, then
$R\to\infty$, both equal $U_K(s)$.
\end{lem}
\begin{proof}
\emph{Upper estimate.}
Move the Gaussian expectation inside the logarithm by Jensen's
inequality. The Gaussian integral adds
$Kt\sum_x(|Y_x|^2-|(B_RY)_x|^2)$ to the deterministic exponent.
Using $|Y_x|^2=1-X_x^2$ and preservation of the spatial sum by $B_R$,
the result after centering is
\[
    F_{L,t,R,K}(s)\le\frac{1}{tV}
          \log P_L\exp\left(t\sum_x A_x\right),\qquad
    A_x=sX_x-X_x^2+1/N-K|(B_RY)_x-Q|^2 .
\]
The secant on the right is at most the expectation of $A_0$ in
the deterministically tilted law, by convexity and translation
invariance. With $R,K$ fixed, any successive local limit as
$L\to\infty$ and $t\downarrow0$ is stationary Gibbs for the
original model. Indeed each finite-region conditional density has
a fixed finite range and its added interaction vanishes uniformly
as $t\downarrow0$. Decompose this law into phases and apply
$\mu|(B_RY)_0-Q|^2\ge|M_\perp(\mu)-Q|^2$ in each phase, using
Proposition~\ref{pr:tail}. This gives the upper estimate.

\smallskip
\noindent\emph{Lower estimate.}
Fix a phase $\mu$ and tile the interior of the fundamental cube
by cubes $D$ of side $H$ with one untouched layer between them.
Use \eqref{eq:local} with the parts of $V_t$ in these cubes and
the remaining single-site terms on the complement. At fixed
$H,R,K$ expand each conditional log normalizer in $\sqrt t$.
Writing $a_x=sX_x+(K-1)X_x^2+2KQ\cdot Y_x$, one obtains
\begin{align*}
 \E_g\mu\left[\log\gamma_D
    \exp\left(t\sum_{x\in D}a_x+\sqrt{2Kt}\sum_{x\in D}g_x\cdot Y_x\right)\right]
 &=t\sum_{x\in D}\mu(a_x)\\
 &\quad +Kt\,\Xi_D+O_{H,R,K,s}(t^{3/2}),
\end{align*}
where
\[
 \Xi_D=\sum_{x,y\in D} C_R(x,y)
       \left\{\mu(Y_x\cdot Y_y)
              -\mu\bigl[(\gamma_DY_x)\cdot(\gamma_DY_y)\bigr]\right\}.
\]
The second derivative supplies the conditional covariance. The
third derivative is bounded for $0\le\sqrt t\le1$ by a constant
times $(1+\sum_{x\in D}|g_x|)^3$ at fixed parameters, by boundedness
of the spins. Only a sum of log normalizers is averaged, so the
Gaussian correlations between different cubes produce no cross
terms. The complement contributes its deterministic first moments.

After division by $tV$ send $L\to\infty$ at fixed $t$, removing
the surface cost, then let $t\downarrow0$. Next send $H\to\infty$
at fixed $R$. At distance at least $j$ from the boundary of $D$,
\[
 \|\gamma_DY_x-M_\perp\|_{L^2(\mu)}
 \le \|\gamma_{x+[-j,j]^d}Y_x-M_\perp\|_{L^2(\mu)}
                         \longrightarrow0 .
\]
Here and below cubes are intersected with the lattice. The
inequality follows by conditioning on the smaller exterior sigma
field and the limit by reverse martingale convergence and
Proposition~\ref{pr:tail}. It is uniform over the finitely many
parities of $x$. Thus the product of conditional means in $\Xi_D$
can be replaced in the bulk by $|M_\perp|^2$, whose contribution
vanishes by the zero row sums. The bounded absolute row sums and
fixed range of $C_R$ make the boundary errors negligible.

For a local function $f$ put
$\overline\mu(f)=2^{-d}\sum_{z\in\{0,1\}^d}\mu(f\circ\tau_z)$,
where $(\tau_z S)_x=S_{x+z}$. The remaining covariance contribution
per site, including its coefficient, is
\[
                        K\overline\mu\bigl(|Y_0|^2-|(B_RY)_0|^2\bigr).
\]
This follows by expanding $B_R^*B_R$ in the spatial sum. As
$R\to\infty$, the averages converge in $L^2(\mu)$ to $M_\perp$
by the mean ergodic theorem applied separately to the parity
classes, all of which have the same mean. Adding the deterministic
terms and subtracting the constant in \eqref{eq:F} gives exactly
the expression for $\mu$ in \eqref{eq:uk}. Take the supremum over
phases to finish the proof.
\end{proof}

\subsection{Passage to a holomorphic limit}

\begin{proof}[Proof of Proposition~\ref{pr:hol}]
For fixed $g$ and $\re s>0$ the linear fields in \eqref{eq:tilt}
lie in \eqref{eq:cone}. To generate the quadratic term, attach a
new unit spin $S'_x$ at each site with interaction
\[
                     A S_x\cdot S'_x+t(K-1)X_x X'_x ,
                     \qquad A>0 .
\]
The longitudinal coupling is $A+t(K-1)\ge A$, the operator norm
of the transverse coupling. Give each auxiliary spin a positive
first field and then let it decrease to zero. Divide per auxiliary
site by $\int e^{A S_x\cdot S'}\,dS'$, independent of $S_x$.
As $A\to\infty$ the corresponding probability kernel concentrates
at $S_x$ uniformly by rotation symmetry. Both limits are locally
uniform in $s$ at fixed volume. The zero-free theorem
\eqref{eq:cone}, Hurwitz's theorem and positivity for real $s>0$
give nonvanishing for the required partition function.

Choose the logarithm real for real positive $s$. Its real part
is bounded by the real logarithm at $\re s$. At fixed volume the
latter has on compact sets an upper bound of the form
$C(1+\sum_x|g_x|)$, and the absolute value of the log at $s=1$
has the same bound. Borel--Carath\'eodory along a finite chain of
disks thus provides a locally integrable majorant in $g$ for the
complex logarithm. Gaussian expectation preserves holomorphy.
After centering, the upper estimate in Lemma~\ref{lem:pinlimit}
gives the uniform bound
\[
                     \re F_{L,t,R,K}(s)\le\re s+1/N .
\]

Rotate a phase of radius $m$ to have $M_\perp=Q$ and
$M_1=\sqrt{m^2-q^2}$. Its value in \eqref{eq:uk} bounds $U_K(s)$
below independently of $K$. The supremum decreases with $K$,
so $U$ is finite. Choose $K\to\infty$ through integers and then
$R$ large, $t$ small and $L$ large, in that order of accuracy, to
match $U_K$ on successively longer finite lists of positive rationals
including one. Lemma~\ref{lem:pinlimit} allows simultaneous accuracy
on each finite list. The resulting holomorphic functions have
locally bounded real parts from above and bounded real values at
one. Borel--Carath\'eodory and Montel's theorem give a locally
uniformly convergent subsequence. Its limit agrees with $U$ on
the positive rationals and hence on the positive axis, since the
suprema in \eqref{eq:uk} are uniformly $1$-Lipschitz there.
\end{proof}

\section{Equality of magnetization magnitudes}\label{sec:radii}

\begin{thm}\label{th:radii}
Every $\Gamma$-ergodic phase has mean of length $m$. In particular,
every translation-ergodic stationary Gibbs state $\nu$ satisfies
$|\nu(S_0)|=m$.
\end{thm}
\begin{proof}
For $m=0$ the claim follows from the bound on all means. Assume
$m>0$ and write $c=1-1/N$. At a prescribed transverse mean $Q$
of length $q<m$, a phase of radius $r\ge q$, $r>0$, can be
rotated to contribute the line
\begin{equation}\label{eq:line}
             s\sqrt{r^2-q^2}+D_\mu(q^2/r^2-c)
\end{equation}
to the lower bound for $U(s)$, by \eqref{eq:anis}.
For $q=0$ a phase of zero radius contributes zero. Conversely,
at any fixed $s>0$ an approximating sequence for \eqref{eq:uk}
as $K\to\infty$ must have $M_\perp\to Q$, since the unpenalized
terms are bounded. Pass to subsequences of the means and anisotropy
coefficients. For positive limiting radius the corresponding
upper bound is \eqref{eq:line} with the limiting data. No
attainment by a phase of that limiting radius is required.

\smallskip
\noindent\emph{First choice.}
Let $q_*=m\sqrt c$. At $r=m$ the intercept in \eqref{eq:line}
is zero for every phase of that radius. For $q_*\le r\le m$ and
$0\le D\le1$,
\[
 D(q_*^2/r^2-c)\le\frac{m^2-r^2}{m^2}
 \le \frac2m\left(\sqrt{m^2-q_*^2}-\sqrt{r^2-q_*^2}\right).
\]
The first inequality uses $r^2\ge cm^2$, and the second follows
by rationalizing the difference. Thus $U(s)=s\sqrt{m^2-q_*^2}$
for $s>2/m$. Proposition~\ref{pr:hol} and the identity theorem
give this equality for all $s>0$. An actual phase with
$q_*\le r<m$ would supply a strictly positive intercept by
Proposition~\ref{pr:signs}, impossible as $s\downarrow0$.

\smallskip
\noindent\emph{Second choice.}
If a smaller radius occurs, let $q<q_*$ be such a radius, possibly
zero, and prescribe a transverse mean of length $q$. The first
step shows that a limiting radius in the upper bound is either
at most $q_*$ or equal to $m$. In the latter case the sequence
must eventually have radius $m$. The best line of radius $m$ is
\[
             s\sqrt{m^2-q^2}+D_*(q^2/m^2-c),
\]
where $D_*>0$ is the minimum at radius $m$ given by
Proposition~\ref{pr:signs}. All other contributions are bounded
above by $s\sqrt{q_*^2-q^2}+1/N$ from \eqref{eq:uk}. Thus the
displayed line equals $U$ for all large positive $s$, and by
analyticity for every $s>0$. Its intercept is strictly negative.
The competing phase contributes $D_\mu/N>0$ if $q>0$ and zero
if $q=0$. For small $s>0$ this contradicts the asserted line.
This proves equality of the radii for $\Gamma$-ergodic phases.
\end{proof}

To see the assertion for full translation ergodicity, decompose a
stationary $\nu$ over its $\Gamma$-ergodic components. In each
component the spin average over cubes converges almost surely to
its mean vector, by applying the ergodic theorem to each parity
class and using Proposition~\ref{pr:tail}. Thus the length of the
limiting average is $m$ almost surely under $\nu$, also when
$m=0$. If $\nu$ is ergodic for all translations, the same average
converges to $\nu(S_0)$.

\section{Sparse fields at a prescribed direction}\label{sec:sparse}

For $u\in\om$ let $\GG_u=\{\mu\in\GG:M(\mu)=mu\}$.
When $m=0$ this is all of $\GG$. It is a nonempty compact convex
set, and every ergodic decomposition of one of its laws is supported
on phases in the same set by maximality. Every member is invariant
under the stabilizer of $u$ by Proposition~\ref{pr:signs}.
Our task is to show that $\GG_u$ is a singleton.

First we record a uniform-field identity. Write $p(\beta,h)$ for
the infinite-volume log partition function per site in a uniform
field $hu$. Rotation invariance makes it independent of the unit
direction $u$. For finite-range bounded interactions the limit
exists by tiling cubes and estimating the bonds between tiles.
More explicitly, tiling a large cube by cubes of side $l$ changes
the log partition function per site by $O_{\beta,h}(1/l+l/L)$
after removing the crossing bonds and the leftover strip.
Periodic and free boundary conventions agree in the limit.

\begin{lem}\label{lem:pressure}
For any unit $u$, $\partial_h^+p(\beta,0)=m$.
\end{lem}
\begin{proof}
For $h>0$ apply \eqref{eq:entropy} and \eqref{eq:surface} with a
stationary state of mean $mu$. This gives
$p(\beta,h)-p(\beta,0)\ge hm$ after taking $L\to\infty$. For the
other direction the finite-volume secant is bounded above by the
derivative at $h$, which is the mean spin in direction $u$ in the
tilted periodic law. Take a stationary local limit at fixed $h$
and then let $h\downarrow0$. Every resulting limit is stationary
Gibbs at zero field by the finite-region identities and thus has
directional mean at most $m$.
\end{proof}

Fix $u$ with $0<u_1<1$, a finite set $D\subset\Z^d$ and a finite
list of real fields $v_i=(v_{i,x})_{x\in D}$, $1\le i\le a$, with
$v_{i,x}^1>0$. Write
\begin{equation}\label{eq:patterns}
        W_i=\sum_{x\in D}v_{i,x}\cdot S_x,\qquad
        f_i=e^{t b_i W_i},\qquad b_1=b,\quad b_i=1\ (i>1).
\end{equation}

\begin{lem}[Sparse fields]\label{lem:probe}
There is a disk about $b=1$, independent of $0<t\le1$, on which
there is a holomorphic function $F_t$ with $|F_t|\le Ct$.
On the real interval in the disk it satisfies, for every choice
of real $c_i>0$,
\begin{equation}\label{eq:sandwich}
 \begin{aligned}
   \sup_{\mu\ {\rm phase\ in}\ \GG_u}\sum_i\log\mu(f_i)
                    &\le F_t(b)\\
                    &\le\sup_{\mu\in\GG_u}
                         \sum_i\bigl(\log c_i+\mu(f_i)/c_i-1\bigr).
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Choose $H>0$ and $0<\delta<2^{-d}$. On an even torus let
$\Gamma_L$ be its even sublattice. At each $z\in\Gamma_L$ independently
activate each pattern $i$ with probability $p_0=2^d\delta$.
Write $\xi_{z,i}$ for the resulting bits. The expected number of
active copies of each pattern is $\delta V$. Consider
\begin{equation}\label{eq:sparse}
 F_{L,\delta,H,t}(b)=\frac1{\delta V}\E_\xi\log P_L
 \left[\exp\left(\delta H\sum_x u\cdot S_x\right)
       \prod_{z,i}(f_i\circ\tau_z)^{\xi_{z,i}}\right]-Hm .
\end{equation}
There is a fixed disk about one on which every individual field
$t b_i v_{i,x}$ satisfies \eqref{eq:cone}, by strict positivity
of the first coordinates and finiteness of the list. The background
field $\delta H u$ satisfies it everywhere as well. The cone is
closed under addition, so overlaps cause no obstruction. Use the
holomorphic logarithm real on the real interval, taking a disk
of radius less than one. Its real part is bounded above by the
logarithm at the real part of $b$.

With only the background field present, the centered quantity in
\eqref{eq:sparse} tends to zero as $L\to\infty$ and then
$\delta\downarrow0$ at fixed $H$, by Lemma~\ref{lem:pressure}.
For real $b$ adding the patterns changes it by at most $Ct$,
by boundedness of the $W_i$ and the expected number of activations.

\smallskip
\noindent\emph{Upper estimate.}
At real $b$ divide each active factor by $c_i$ and add back the
expected log constants. Jensen's inequality and independence of
the bits give the upper bound
\begin{equation}\label{eq:anneal}
 \sum_i\log c_i-Hm+
 \frac1{\delta V}\log P_L\exp\left(
  \delta H\sum_xu\cdot S_x+
  p_0\sum_{z\in\Gamma_L,i}(f_i\circ\tau_z/c_i-1)\right).
\end{equation}
Indeed $\log(1+p_0(a'-1))\le p_0(a'-1)$ for $a'>0$. For the
last term use convexity as in Lemma~\ref{lem:pinlimit}. At fixed
$H,t,c_i$ the deterministic tilt has finite range, is periodic
under $\Gamma$, and tends locally to zero with $\delta$. Every
successive local limit is in $\GG$. Since the centers have the
specified parity, the resulting upper estimate is
\[
       \sup_{\mu\in\GG}\left[
          H\bigl(u\cdot M(\mu)-m\bigr)
                 +\sum_i\bigl(\log c_i+\mu(f_i)/c_i-1\bigr)\right].
\]
As $H\to\infty$ this tends to the supremum restricted to $\GG_u$.
Indeed the other terms are continuous and bounded on $\GG$, and
$u\cdot M(\mu)=m$ is equivalent to membership in $\GG_u$.

\smallskip
\noindent\emph{Lower estimate.}
Fix a phase $\mu\in\GG_u$ and let $J$ exceed the maximum norm of
every site of $D$. Write $B_J=[-J,J]^d\cap\Z^d$. Discard any
active pattern that has another active pattern within maximum
distance $2J+2$, counting other types at the same center. Discard
also those within $J+2$ of the fundamental cube boundary. By a
union bound, the expected discarded number divided by $\delta V$
is at most
\[
                C_{a,d}\bigl(\delta(2J+3)^d+(J+2)/L\bigr).
\]
The normalized cost of discarding them is bounded by $Ct$ times
this expression. The remaining boxes $z+B_J$ are separated by at
least one layer. Remove the background field inside these boxes
at normalized expected cost at most $C_{a,d}H\delta(2J+1)^d$.

Apply \eqref{eq:local} to the retained patterns, keeping the
background on the complement. Each retained pattern of type $i$
contributes $\mu(\log\gamma_{B_J} f_i)$ by invariance under
$\Gamma$. Restoring the missing background sites in the linear
expectation has the same cost bound and gives $Hm$ after
normalization. The entropy cost is at most $C/(\delta L)$.
Take $L\to\infty$ and then $\delta\downarrow0$ for fixed $H,J,t$.
All the stated errors disappear and each type has limiting
normalized count one. This yields the lower bound
$\sum_i\mu(\log\gamma_{B_J} f_i)$. Now let $J\to\infty$.
Proposition~\ref{pr:tail} and the reverse martingale theorem give
$\gamma_{B_J} f_i\to\mu(f_i)$ in $L^1$. These variables are bounded
away from zero at fixed parameters. This gives the lower estimate
in \eqref{eq:sandwich} for every trial phase.

\smallskip
\noindent\emph{One holomorphic function for both estimates.}
At fixed $t$ take $H$ large, then $\delta$ small and then $L$ large
on a diagonal sequence. Impose the preceding inequalities to
vanishing error on increasing finite lists of real rational $b$
and positive rational tuples $(c_i)$. The lower estimate uses
arbitrarily accurate trial phases for the finitely many lower
suprema. Require also that the background expression tend to
zero. The bounds for real $b$ give an upper bound $Ct+o(1)$ on
the real part on the complex disk and an absolute bound of the
same order at one. Borel--Carath\'eodory and Montel's theorem
give a subsequential limit with $|F_t|\le C't$ on a smaller fixed
disk. Continuity extends both inequalities to all real parameters
there, since the real functions in the suprema are locally
equicontinuous. This proves the lemma.
\end{proof}

\section{Separating the first unequal moment}\label{sec:moments}

Suppose that two laws in $\GG_u$ differ for some fixed $0<u_1<1$.
Polynomials in finitely many spins separate probability laws.
Let $k$ be the least total degree of a distinguishing moment.
Then $k\ge2$, since all one-site means agree. Choose a finite site
set $D$ witnessing this difference and a reference phase
$\mu_0\in\GG_u$. For real fields $v=(v_x)_{x\in D}$ put
\begin{equation}\label{eq:moment}
       P_\mu(v)=(\mu-\mu_0)
                    \left[\left(\sum_{x\in D}v_x\cdot S_x\right)^k\right].
\end{equation}
The span $\mathcal L$ of the $P_\mu$ is a nonzero finite-dimensional
space by polarization. Its elements are invariant under simultaneous
orthogonal transformations fixing $u$. They are harmonic in
each $v_x$ separately. Applying the Laplacian in that variable
inserts $k(k-1)|S_x|^2$ and leaves a moment of degree $k-2$,
whose difference vanishes because $|S_x|=1$.

\begin{lem}\label{lem:harmonic}
No nonzero element of $\mathcal L$ is nonnegative throughout
$\mathcal C=\{v:v_x^1>0\text{ for all }x\in D\}$.
\end{lem}
\begin{proof}
Suppose such a polynomial exists. Fix an ordering of the sites and
take the lexicographically greatest nonzero multihomogeneous
component in the site variables. It remains nonnegative on
$\mathcal C$, by successively scaling each variable to infinity
and retaining its leading coefficient. The component retains
the symmetry and separate harmonicity since both properties
hold in each multidegree.

For a variable of positive degree $j$ fix the other variables in
their open half-spaces so that the slice is nonzero. A homogeneous
harmonic polynomial of degree $j>0$ nonnegative on a hemisphere
must be a positive multiple of the first coordinate. Indeed, for
even $j$ it would be nonnegative on the sphere and have zero
spherical mean. For odd $j>1$, multiplication by the first
coordinate would give a nonnegative nonzero function of integral
zero by orthogonality of spherical harmonics of distinct degrees.
For $j=1$ the statement follows from linearity.

Varying the other arguments in open sets shows that each active
variable occurs only linearly and only through its first coordinate.
The component is a positive multiple of a product of first
coordinates. Reflecting the component of $e_1$ orthogonal to $u$
to its negative fixes $u$ and takes $e_1$ to a nonparallel vector,
since $0<u_1<1$. The product cannot be invariant under this
reflection, a contradiction also for $N=2$.
\end{proof}

Let $E(v)\in\mathcal L^*$ denote evaluation at $v$. By separation
and Lemma~\ref{lem:harmonic}, zero is interior to the convex hull
of $\{E(v):v\in\mathcal C\}$. Choose convex representations of
small positive and negative multiples of a basis of $\mathcal L^*$.
Adding these representations gives a positive linear combination
equal to zero, with the evaluations spanning the dual. Absorb
each weight into its field by scaling by its $k$th root. Thus a
finite list in $\mathcal C$ satisfies
\begin{equation}\label{eq:balance}
       \sum_{i=1}^a E(v_i)=0,\qquad
               \operatorname{span}\{E(v_i):1\le i\le a\}=\mathcal L^*.
\end{equation}
Order the patterns so that $P_\mu(v_1)$ is nonconstant in $\mu$.

\begin{prop}\label{pr:unique}
For every unit vector $u$, $\GG_u$ consists of one law.
\end{prop}
\begin{proof}
Continue with the assumed first unequal moment and the list
in \eqref{eq:balance}. Apply Lemma~\ref{lem:probe} to these
patterns and take $c_i=\mu_0(f_i)$ at each real $b$ near one.
Agreement of the lower moments gives, uniformly in $\mu\in\GG_u$,
\[
 \frac{\mu(f_i)}{\mu_0(f_i)}-1
        =\frac{t^k b_i^k}{k!}P_\mu(v_i)+O(t^{k+1}).
\]
The same expansion holds for $\log\mu(f_i)-\log\mu_0(f_i)$.
The leading expression is affine in the law, so its supremum
over phases in $\GG_u$ equals its supremum over all of $\GG_u$.
This gives agreement of the two estimates to the required order.

For small $t>0$ define
\[
     A_t(b)=\frac{k!}{t^k}\left(F_t(b)-\sum_i\log\mu_0(f_i)\right).
\]
The reference transforms are uniformly close to one on a fixed
disk, so their logarithms there are holomorphic and $O(t)$.
By \eqref{eq:balance} and $b_i=1$ for $i>1$, for some $0<\rho<1$,
\begin{align}
  \sup_{|b-1|\le\rho}|A_t(b)|&\le C t^{1-k},\label{eq:growth}\\
  A_t(b)&=g(b)+O(t),\qquad
       g(b)=\sup_{\mu\in\GG_u}(b^k-1)P_\mu(v_1)
                     \quad(b\in\R,\ |b-1|\le\rho).\label{eq:corner}
\end{align}
The left and right derivatives of $g$ at one are respectively
$k\inf_\mu P_\mu(v_1)$ and $k\sup_\mu P_\mu(v_1)$. They are
different by the choice of $v_1$.

The complex bound \eqref{eq:growth} grows as $t$ decreases.
To use the rate in \eqref{eq:corner}, put $t_n=2^{-n}$ and let
$Q_n$ be the Taylor polynomial of $A_{t_n}$ at one through degree
$(k+1)n$. On $I=[1-\rho/2,1+\rho/2]$ the Cauchy remainder is at most
$2C\,2^{n(k-1)-(k+1)n}$. Thus $\|Q_n-g\|_I=O(2^{-n})$. Markov's
polynomial inequality on $I$ gives
\[
   \|Q_{n+1}'-Q_n'\|_I
      \le \frac{2(k+1)^2(n+1)^2}{\rho}\|Q_{n+1}-Q_n\|_I
      =O_{k,\rho}(n^2 2^{-n}).
\]
The derivatives converge uniformly, forcing $g$ to be continuously
differentiable in the interior of $I$. This contradicts its
one-sided derivatives. Hence all local moments agree and polynomial
density proves uniqueness for the chosen oblique $u$. Rotation of
the original model proves it for every $u$.
\end{proof}

\section{Classification of the Gibbs states}\label{sec:conclusion}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Theorem~\ref{th:radii} every phase has radius $m$.
Proposition~\ref{pr:unique} identifies a unique law for each
possible phase mean. Such a law is itself a phase, since its
ergodic components have that same mean and belong to the same
singleton. Proposition~\ref{pr:tail} gives tail triviality.
Moreover, translation by any lattice vector preserves $\Gamma$-invariance and the one-site mean, and thus fixes this law by
uniqueness.

For $m=0$ we have a single law in $\GG$. For $m>0$, rotations
give $R_*\mu_u=\mu_{Ru}$. The map $u\mapsto\mu_u$ is continuous since
any subsequential weak limit as $u_j\to u$ has the prescribed mean
$mu$ and belongs to $\GG$, so equals $\mu_u$. Decomposition into
phases gives \eqref{eq:mixture} for every law in $\GG$.
Under $\mu_u$ the spatial average over increasing cubes converges
almost surely to $mu$ by the ergodic theorem. Hence $\lambda$ is
the distribution under $\mu$ of the limiting average divided by
$m$. This proves uniqueness and shows that every law in $\GG$
is stationary.

Finally let $\nu$ be invariant under any finite-index sublattice
$\Delta$. The proof of Lemma~\ref{lem:swap} applies using
a positive-density grid in each class modulo $\Delta$. Consequently
almost every conditional law of $\nu$ given its spin tail is
invariant under all bond-plane reflections by
Lemma~\ref{lem:reconstruct}. Their compositions give translations
by two in every coordinate. Thus $\nu$ itself lies in $\GG$, and
the preceding result applies.
\end{proof}

In particular, equality of radii is sufficient to determine the
length of the empirical magnetization in every stationary state.
For the full classification, Proposition~\ref{pr:unique} also
determines the conditional local distribution given its direction.

\section{Pressure and spontaneous magnetization}\label{sec:thermo}

\subsection{Bond energy}

By Theorem~\ref{th:main} all stationary zero-field laws at a fixed
$\beta$ have identical expectations of each $S_0\cdot S_{e_j}$.
Let $e(\beta)$ be the sum of these $d$ expectations, with $e_j$
the positive coordinate unit vectors. The derivative in $\beta$
of the zero-field torus pressure is the corresponding sum on the
torus. For any sequence $\beta_n\to\beta>0$ and even $L_n\to\infty$,
subsequential local limits are stationary Gibbs states at $\beta$,
so the torus derivatives converge to $e(\beta)$. The same compactness
argument for infinite-volume states gives continuity of $e$.
By convexity the secant of $p(\,\cdot\,,0)$ between $\beta$ and
$\beta'$ lies between $e(\beta)$ and $e(\beta')$, by first taking
the torus limit. Hence $\partial_\beta p(\beta,0)=e(\beta)$.

\subsection{One and two dimensions}

We include the continuous-symmetry argument for these dimensions,
in the spirit of Pfister \cite{pfister2}. Fix a coordinate spin
plane and a rotation angle $\alpha$. For a finitely supported
real function $f$ on the lattice let $T_f$ rotate the spin at $x$
in that plane by $\alpha f(x)$. Given any Gibbs law $\mu$, compute
relative entropy by conditioning outside the support of $f$.
Rotations preserve the single-site measure, and averaging the two
opposite angles cancels the sine terms. Bond by bond this gives
\[
  H((T_f)_*\mu\mid\mu)+H((T_{-f})_*\mu\mid\mu)
      \le \beta\alpha^2\sum_{\{x,y\}:|x-y|_1=1}
                                    (f(x)-f(y))^2 .
\]
Indeed the sum of the two energy differences on a bond is bounded
above by $2\beta(1-\cos(\alpha(f(x)-f(y))))$ since the scalar
product of the planar projections is at most one.

For $d\le2$ take
$f_R(x)=(1-\log(1+|x|_\infty)/\log(1+R))_+$.
Then $f_R(0)=1$ and the sum of squared differences is bounded by
\[
       \frac{C_d}{\log^2(1+R)}
                      \sum_{j=0}^{R-1}(j+1)^{d-3}
                                     \longrightarrow0 .
\]
Pinsker's inequality makes the one-site law at zero invariant under
the chosen rotation. Varying the plane and angle gives zero mean.
In particular $m(\beta)=0$ at every positive finite $\beta$ in
these dimensions.

\subsection{The zero Fourier mode in higher dimensions}

We recall the infrared estimate of Fr\"ohlich, Simon and Spencer
\cite{fss}. On the even torus let $A=\beta(-\Delta)$, where the
positive lattice Laplacian has Fourier symbol
$a(k)=2\sum_{j=1}^d(1-\cos k_j)$. For real vector fields $f$,
with the counting inner product,
\begin{equation}\label{eq:gauss}
                  \log P_L\exp\bigl((Af,S)\bigr)\le(f,Af)/2 .
\end{equation}
Indeed maximize the integral with exponent $-(S-f,A(S-f))/2$
modulo constant fields. A maximum exists by coercivity on the
mean-zero subspace and boundedness of the spins. Reflection across
two opposite planes bisecting bonds bounds this integral by the
geometric mean of the integrals for the two mirror extensions of
the half-fields. This is Cauchy--Schwarz for the product of the
positive definite Gaussian kernels
$e^{-\beta|v-w|^2/2}$ on the shifted spins across the cut.
Both mirror extensions of a maximizer therefore maximize.
Choose a maximizer with the fewest unequal neighboring field values.
If any unequal bond crossed a cut, the counts in the two extensions
would sum to strictly less than twice the original count.
Thus a constant field maximizes. Expanding the square proves
\eqref{eq:gauss}.

Let $\rho_{L,\beta}$ be the spectral probability measure of the
dot-product two-point function, having mass
\[
         \rho_{L,\beta}(\{k\})=
           V^{-2}P_L\left(\left|\sum_x S_x e^{ik\cdot x}\right|^2\right)
\]
at each torus frequency. Fourier inversion gives total mass one.
Differentiating \eqref{eq:gauss} twice at zero along each component,
testing the real and imaginary parts of a Fourier mode and summing
over components gives
\[
                  \rho_{L,\beta}(\{k\})\le\frac{N}{\beta V a(k)}
                              \qquad(k\ne0).
\]
For a subsequential torus limit, Riemann sums against continuous
functions supported away from zero give the bound on the off-zero
part of its spectral measure $\rho_\beta$. To identify the atom
at zero use the Fourier expression for the mean square of the
spatial spin average. The squared normalized Fourier sum of an
increasing cube is bounded by one and tends pointwise to the
indicator of zero. On the spin side, \eqref{eq:mixture} and the
ergodic theorem give the limit $m(\beta)^2$, including when $m=0$.
Thus
\begin{equation}\label{eq:spectral}
      \rho_\beta=m(\beta)^2\delta_0+\eta_\beta,\qquad
          0\le d\eta_\beta(k)\le
                \frac{N}{\beta a(k)}\,\frac{dk}{(2\pi)^d}.
\end{equation}

Let $\beta_j\to\beta>0$ and for each $j$ choose a torus-limit state
at $\beta_j$. Along any locally convergent subsequence the limiting
law is stationary Gibbs at $\beta$. Its spectral measure is the
weak limit, by convergence of every Fourier coefficient. For
$d\ge3$ the majorant in \eqref{eq:spectral} is integrable and
uniform near $\beta$. Testing against continuous cutoffs shrinking
to zero therefore gives convergence of the masses at zero. The
limiting atom is $m(\beta)^2$ by the classification at $\beta$.
Consequently $m(\beta_j)\to m(\beta)$.

\begin{proof}[Completion of the proof of Theorem~\ref{th:thermo}]
The pressure identities follow from Lemma~\ref{lem:pressure} and
the bond-energy argument above. For $d\ge3$ the integrated
upper bound on $\eta_\beta$ is less than one at sufficiently
large $\beta$, giving $m(\beta)>0$.

For small $\beta$, condition in a cube on the transverse spins,
the absolute first coordinates and the exterior spins. The first
coordinate signs form an Ising system with couplings
$\beta|X_x X_y|\le\beta$. Ferromagnetic monotonicity bounds their
absolute mean by the mean with all exterior signs positive.
In the high-temperature expansion every term of the one-point
numerator contains a simple path from the site to the pinned
boundary. Removing the path leaves a term of the partition sum
and costs at most $(\tanh\beta)^j$ for a path of length $j$.
Hence at distance $l$ from the exterior the absolute mean is
bounded by $\sum_{j\ge l}(2d\tanh\beta)^j$. Integrate over the
conditioning variables, using $|X_x|\le1$, and let $l\to\infty$.
This gives $m(\beta)=0$ when $2d\tanh\beta<1$. The onset is
therefore positive and finite. Continuity implies $m(\beta_c)=0$.
\end{proof}

\end{document}